\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.4in,textheight=9.16in,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Coloring P5-free graphs with at most omega squared colors},
 pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\U}{\mathcal U}
\newcommand{\calP}{\mathcal P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\title{\vspace{-2.5em}Coloring $P_5$-free graphs with at most $\omega^2$ colors}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle
\begin{abstract}
Every finite graph $G$ with no induced five-vertex path satisfies
$\chi(G)\leq\omega(G)^2$. This proves the quadratic bound conjectured
by Choudum, Karthick and Shalu, and no smaller exponent suffices.
We prove a weighted form with prescribed lists. Give each vertex a
nonnegative integer weight $b_v$ and fix any maximum-weight clique.
Give its vertices disjoint label sets of their respective weights.
Let $S_v$ collect the labels of clique vertices nonadjacent to $v$,
including $v$ itself if it lies in the clique. Then $v$ can receive
$b_v^2$ distinct colors from $S_v\times S_v$,
with disjoint sets on adjacent vertices. The key step is to pool
ordered pairs from several rows of the same label square and color
a single quotient graph for all those rows.
\end{abstract}

\section{Introduction}

How fast can the chromatic number grow with the clique number if we
exclude the five-vertex path $P_5$ as an induced subgraph?
Gy\'arf\'as \cite[Problem~2.7]{Gya} asked for the order of growth.
Nguyen \cite[Theorem~1.3]{Ng} proved that a polynomial suffices.
The quadratic conjecture of Choudum, Karthick and Shalu \cite{CKS}
asks whether $\chi(G)\leq c\,\omega(G)^2$ for some absolute $c$.
We prove this with $c=1$.

All graphs are finite, simple and undirected. We write $\chi$ and $\omega$
for chromatic number and clique number. An $H$-free graph has no induced
copy of $H$. For integer demands $d_v\geq0$, a multicoloring
assigns a set $P_v$ of $d_v$ colors to each vertex $v$, with
$P_u\cap P_v=\varnothing$ for every edge $uv$. Write $\chi_d(G)$ for the
minimum size of the union of these sets. For weights $b_v\geq0$ write
$b(C)=\sum_{v\in C} b_v$ and $\omega_b(G)=\max_C b(C)$ over cliques,
including the empty clique. Write $b^2=(b_v^2)_{v\in V(G)}$ and
$S^2=S\times S$ for a set $S$.

\begin{theorem}[Multicoloring from a maximum-weight clique]\label{thm:main}
Let $G$ be $P_5$-free, let $b_v$ be nonnegative integers, and let $Q$
be any clique of weight $\omega_b(G)$. Give each $q\in Q$ a set $L_q$
of $b_q$ labels, all these sets pairwise disjoint. Put
\[
 L=\bigcup_{q\in Q} L_q,\qquad
 S_v=\bigcup_{\substack{q\in Q\\vq\notin E(G)}}L_q .
\]
There is a multicoloring with $P_v\subseteq S_v^2$ and $|P_v|=b_v^2$
for every $v$. In particular, $\chi_{b^2}(G)\leq\omega_b(G)^2$.
\end{theorem}

The list at $v$ is the entire square $S_v^2$. Once $Q$ and its labels
are fixed, all these lists are determined. Since there are no loops,
$S_q=L_q$ for $q\in Q$, so each clique vertex uses its whole square.
The multicoloring is integral in the sense that each pair is taken
whole or omitted at a vertex.

\begin{corollary}\label{cor:ordinary}
Every $P_5$-free graph $G$ satisfies $\chi(G)\leq\omega(G)^2$.
\end{corollary}
\begin{proof}
Set $b_v=1$ for every vertex. Each vertex then takes one of the
$|L|^2=\omega(G)^2$ ordered pairs.
\end{proof}

\paragraph{Why the list restriction matters.}
A bound of $\omega^2$ on the choice number would require a coloring
from \emph{every} assignment of lists of size $\omega^2$. Consider
$K_{35,35}$, which has clique number two and no induced $P_4$.
Use the standard Property~B construction \cite{BK}. Give each side all
$\binom{7}{4}=35$ four-element subsets of seven colors, once each.
Each side needs at least four colors since any three miss a list.
The sides need disjoint colors, requiring eight. With unit weights
and any edge as $Q$, Theorem~\ref{thm:main} forces just one diagonal
pair on each side.

\paragraph{Previous bounds.}
For $\omega=\omega(G)\geq3$, Scott, Seymour and Spirkl \cite{SSS}
proved $\chi(G)\leq\omega^{\log_2\omega}$. Nguyen's polynomial bound
$\chi(G)\leq\omega^d$ holds for an absolute $d$ that he did not
optimize \cite[Section~10]{Ng}. Chen, Wu and Xu
\cite[Conjecture~1.2 and Theorems~1.1--1.2]{CWX} proved the quadratic
bound with $c=1$ for graphs excluding both $P_5$ and $C_5$. More
generally, for that class they proved
\[
  \chi_d(G)\leq W(d)^2,\qquad
  W(d)=\max_{C\text{ clique}}\sum_{v\in C}\sqrt{d_v}
\]
for arbitrary nonnegative integer demands.
They reserve colors for modules of nonneighbors of a chosen vertex.
Here we allow induced pentagons and prescribe the lists. Our
constant-one bound for multicoloring applies to square demands.
For arbitrary demands three applications give
$\chi_d(G)\leq(40/21)W(d)^2$ on all $P_5$-free graphs
(Section~\ref{sec:variants}).

Wu and Peng \cite[Theorem~1.1]{WP} obtained a fractional coloring of cost at most
$\omega_b(G)^2$ for demands $b_v^2$ with real nonnegative weights.
We use their formulation of the row property
\cite[Lemma~3.1]{WP}. A fractional coloring may distribute a unit of
mass over several stable sets. To select whole colors we must
coordinate the choices made in different rows.

\paragraph{Proof overview.}
Take the disjoint union of a pentagon and a single edge. With unit weights,
choose the edge as $Q$, with labels $1$ and $2$.
For either fixed first label, the pentagon has only two second labels.
Coloring the whole pentagon separately in each row fails, since it needs
three colors. Together the two rows of the label square offer four ordered pairs.

We decompose each row by unions and joins, using Hall's condition to
allocate second labels until we reach a singleton or a prime step.
These stops synchronize across rows. At a prime step we pool the incoming
pairs and color the quotient on its children once by induction. At the next stop let $r$
be the residual demand before squaring and $s$ the number of rows.
A group of $a$ rows uses $x$ tokens from the old palette and
$r-x$ new second labels. The old tokens give $x^2$ pairs, while each
new label works in all $a$ rows. Summing $s(x^2+a(r-x))\geq ar^2$ over the groups
guarantees $r^2$ pairs in total. To prove properness we trace one
pair back along the row given by its first coordinate.

The example in Section~\ref{sec:example} shows how two different prime
steps can supply the same vertex. Appendix~\ref{sec:sharp} proves
sharpness of the exponent. It does not assert asymptotic optimality of
the leading constant for ordinary coloring.

\section{Rows and their common subgraphs}\label{sec:rows}

We induct on $|V(G)|$. The empty graph needs no colors. Delete vertices
of weight zero, if any, and restrict $Q$ to the remaining graph.
This preserves all labels and the maximum clique weight. Apply induction
and restore the deleted vertices with empty sets. We may thus assume
positive weights. We identify a vertex set with its induced graph.

\pagebreak
For $i\in L$, the \emph{row} $B_i=\{v:i\in S_v\}$ consists of the
vertices that may use $i$ as first coordinate. Its label owner is
isolated in $B_i$. Write $\U(C)=\bigcup_{v\in C}S_v$. For every clique $C$,
\begin{equation}\label{eq:clique}
                         b(C)\leq |\U(C)|.
\end{equation}
Indeed, the owners of the labels in $L\setminus\U(C)$ are disjoint from
$C$ and adjacent to all of $C$. Adjoining them gives a clique of weight
$b(C)+|L|-|\U(C)|\leq |L|$. In particular each vertex occurs in a row.

A \emph{module} of a graph is a set to which each outside vertex is
either complete or anticomplete. Intersecting a module with an induced
subgraph gives a module there. If $D$ is a module of a module $M$, a vertex in
$M\setminus D$ is uniform on $D$ and a vertex outside $M$ is uniform on
all of $M$. Thus $D$ is a module of the whole graph. Two disjoint modules are complete or anticomplete
to one another, since one edge between them forces all cross edges.

The row property follows from a folklore observation
\cite[Lemma~2.7]{Ng}. An outside vertex cannot have mixed adjacency
to two anticomplete connected sets. For distinct owners these sets are the edge
joining them and a component of their common nonneighbors.
Chen, Wu and Xu use the same module argument
\cite[Lemma~3.4 and the proof of Lemma~3.5]{CWX}. We include the short proof.

\begin{lemma}[Row property]\label{lem:row}
Every component of $B_i\cap B_j$ is a module in each of $B_i$ and $B_j$.
For $H\subseteq B_i$, every component of $H\cap B_j$ is a module in $H$.
\end{lemma}
\begin{proof}
If the labels have the same owner then the rows coincide. Otherwise
let $p,q$ own $i,j$ respectively, and let $D$ be a component of
$B_i\cap B_j$. Suppose $y\in B_i\setminus D$ has both a neighbor and
a nonneighbor in $D$. Then $y\notin B_j$ by the choice of component,
so $yq$ is an edge. Also $y\ne p$ since $p$ is isolated in $B_i$.
A path in $D$ from a neighbor to a nonneighbor gives an edge $zz'$
such that $y$ sees $z$ and misses $z'$. Now
\[
                              p,\ q,\ y,\ z,\ z'
\]
induce a $P_5$. Indeed $pq$ is an edge, neither owner is in the
intersection, $p$ misses the last three vertices and $q$ misses the
last two. This contradiction proves the claim in $B_i$, and symmetry
gives it in $B_j$. Upon restriction to $H$, each new component is a
component of some $D\cap H$, hence a module of that module of $H$.
\end{proof}

\subsection{The decomposition tree}

Construct a tree on any nonempty induced graph. A singleton is a leaf.
At a disconnected node take its components as children (a \emph{union}).
If its complement is disconnected take the components of the complement
(a \emph{join}). At every remaining nonsingleton take its inclusion-maximal
proper nonempty modules (a \emph{prime step}). Here the term refers to the
split, since the node itself may have nontrivial modules.

\begin{lemma}\label{lem:tree}
At every nonsingleton node the children form a partition into modules.
At a prime step every nonempty proper module lies in one child. At a join or union a module
meeting two or more children contains each child it meets.
\end{lemma}
\begin{proof}
Consider first a union. If a module meets two components, any vertex
outside it in a met component misses a member in another component.
It therefore misses the entire module. A proper nonempty intersection
with a component would disconnect it. Complementation preserves modules
and proves the join assertion. Components and complement components are
themselves modules.

At a prime step the maximal proper modules cover the vertex set because
singletons are modules. Suppose two distinct such modules $A,B$ overlap.
Their union is a module, since every outside vertex makes the same
adjacency choice on both sets by their intersection. Thus their union is
the whole node. The three sets $A\setminus B$, $A\cap B$, $B\setminus A$
are nonempty. Every vertex of either difference is uniform on the other
module. Comparing the edges between the two differences forces all these
choices to agree. Consequently all cross edges between the three sets
are present or all are absent, contradicting connectedness of the
complement or of the node. This proves disjointness, and maximal extension
places each proper nonempty module in a child.
\end{proof}

Call a leaf or a node at a prime step a \emph{stop}. Every tree node is
a module of the root by transitivity. The stops are exactly the nonempty
modules that are connected and have connected complement, with singletons
included. Indeed, descend the tree with any such module. It cannot
straddle children at a union or join, and at a prime step it lies in one
child unless it is the whole node. Descent ends at equality, necessarily
at a stop.

\subsection{Synchronization}

For nonempty $X$ define its common labels, their number and its residual by
\begin{equation}\label{eq:res}
 S_X=\bigcap_{v\in X}S_v,\qquad s_X=|S_X|,\qquad
 r(X)=\max_{C\text{ clique in }X}\bigl(b(C)-|\U(C)\setminus S_X|\bigr).
\end{equation}
The empty clique and \eqref{eq:clique} give $0\leq r(X)\leq s_X$.
In particular $r(\{v\})=b_v$. The residual measures the largest deficit
on a clique after counting the labels available somewhere on that clique
but not everywhere on $X$.

\begin{lemma}\label{lem:sync}
A stop $D$ of one row is a stop of precisely the rows indexed by $S_D$.
In any such row call its nearest strict ancestor stop, if one exists,
its \emph{predecessor}. For each predecessor $X$ of $D$, the rows in which
$X$ is its predecessor are precisely $S_X$.
\end{lemma}
\begin{proof}
Suppose $D$ is a stop in $B_i$ and $j\in S_D$. Being connected, $D$ lies
in a single component of $B_i\cap B_j$. It is a module of that component
by restriction from $B_i$, hence a module of $B_j$ by
Lemma~\ref{lem:row}. The characterization of stops applies. Conversely
any row containing $D$ has index in $S_D$.

Apply the first assertion to $X$. In each row indexed by $S_X$, the
subtree rooted at $X$ depends only on the induced graph on $X$.
It has the same path from $X$ to $D$, with no intervening stop.
No other row contains $X$.
\end{proof}

Thus we may identify equal stops by their vertex sets. At $D$ the sets
$S_X$ of its distinct predecessors are disjoint. Together with one
singleton for each row in which $D$ has no predecessor they partition
$S_D$. Ancestors are always taken within a particular row.

\section{Allocating tokens between stops}\label{sec:tokens}

For the moment we keep track of single labels. Consider the decomposition
tree of a nonempty graph $H$ with nonnegative integer weights $b$.
The \emph{first stops} are obtained by halting each branch at the first
stop encountered, possibly the root itself. They partition $V(H)$.
A token has a support in $V(H)$. It \emph{meets} a set if its support
intersects it and \emph{covers} the set if its support contains it.
Distinct tokens may have equal supports.

At a union we may reuse tokens. At a join we must decide which
child receives each shared token. The following lemma keeps track of
the number that must be reserved when we reach a stop.

\begin{lemma}[Token allocation]\label{lem:tokens}
Suppose each component of each token support is a module of $H$, and
the finite set of tokens satisfies
\begin{equation}\label{eq:hall}
 b(C)\leq \#\{\text{tokens meeting }C\}
 \qquad(C\text{ a clique of }H).
\end{equation}
Each first stop $D$ can be assigned a set of covering tokens of size
\begin{equation}\label{eq:target}
 \max_{C\text{ clique in }D}
 \bigl(b(C)-\#\{\text{tokens meeting }C\text{ but not covering }D\}\bigr)
\end{equation}
so that completely joined first stops receive disjoint sets.
\end{lemma}

\begin{proof}
We induct on the number of vertices. At a stop, \eqref{eq:hall} bounds
\eqref{eq:target} by the number of covering tokens, so any such choice
works. At a union use every token in every child by restriction.
The component hypothesis persists by the restriction argument in
Lemma~\ref{lem:row}, and \eqref{eq:hall} still holds. The target for
each first stop is unchanged and distinct children are anticomplete.

At a join discard tokens with empty support. Call a token \emph{shared}
if it meets at least two children and \emph{local} otherwise. The support
of a shared token is connected by the join edges. It is therefore a
module and covers each child it meets by Lemma~\ref{lem:tree}.
For a child $Y$ let
\[
 t_Y=\max_{C\text{ clique in }Y}
       \bigl(b(C)-\#\{\text{local tokens meeting }C\}\bigr).
\]
For any set $\mathcal A$ of children, take a witnessing clique in each
and unite them. The union is a clique, and each local token meets at
most one of the chosen cliques. Subtracting their local counts from
\eqref{eq:hall} gives
\[
 \sum_{Y\in\mathcal A} t_Y
 \leq \#\{\text{shared tokens meeting some }Y\in\mathcal A\}.
\]

Make $t_Y$ copies of $Y$ and link each to the shared tokens covering
$Y$. Any set of copies has at least as many neighbors as copies, by
applying the inequality to the children represented. To see that all
copies can be matched, start from an unmatched copy in a maximum
matching. Follow unmatched edges to tokens and matched edges back to
copies. A reachable unmatched token gives an augmenting path, on which
reversing membership increases the matching. Otherwise all reached
tokens are matched to distinct reached copies other than the starting
one. These tokens comprise the entire neighborhood of the reached
copies, contradicting the inequality.

Give each child its local tokens and the shared tokens matched to its
copies. This restores \eqref{eq:hall} there by the definition of $t_Y$.
The component condition persists by restriction. Each removed token was
absent or full on that child, so it contributed nothing to the count
subtracted in \eqref{eq:target} at any first stop below it. Induction
within the children now suffices, since their token sets are disjoint.
\end{proof}

\section{Coloring a quotient and passing colors to its children}
\label{sec:quotient}

Suppose a stop $X$ has a palette $\calP_X\subseteq S_X^2$ of $r(X)^2$
colors. We describe how to pass colors on. Section~\ref{sec:finish}
verifies that each stop receives enough colors.

\subsection{One quotient for all rows of a stop}

For a nonsingleton stop $X$, let $J$ be the graph on its children,
with adjacency for completely joined children. One representative per
child realizes $J$ as an induced subgraph, so $J$ is $P_5$-free.
The owner of a row containing $X$ is isolated in it and hence lies
outside $X$. Thus $|V(J)|\leq |X|<|V(G)|$.

A child $Y$ may have more common labels than $X$. To determine how many
colors it needs from $X$, count as available all labels outside $S_X$,
including any that become common on $Y$. Define
\begin{equation}\label{eq:child}
 y_Y=\max_{C\text{ clique in }Y}
              \bigl(b(C)-|\U(C)\setminus S_X|\bigr).
\end{equation}

\begin{lemma}\label{lem:quotient}
For $j\notin S_X$, the row $B_j$ meets no two adjacent children of $X$.
Moreover $\omega_y(J)\leq r(X)$.
\end{lemma}
\begin{proof}
Restrict Lemma~\ref{lem:row} to $X$ in a row containing it.
Each component of $B_j\cap X$ is a proper module of $X$, hence lies
in one child by Lemma~\ref{lem:tree}. Vertices in adjacent children
would belong to the same component if both belonged to $B_j$.

For a clique $K$ of $J$ choose a clique $C_Y$ attaining
\eqref{eq:child} in each $Y\in K$. Their union $C$ is a clique of $G$.
By the first assertion the sets $\U(C_Y)\setminus S_X$ are pairwise
disjoint. Thus
\[
           \sum_{Y\in K}y_Y=b(C)-|\U(C)\setminus S_X|\leq r(X).
\]
Empty witnesses are allowed.
\end{proof}

By induction on graph order, $J$ has a multicoloring with demands
$y_Y^2$ using at most $\omega_y(J)^2\leq r(X)^2$ colors. Inject its
entire color set into $\calP_X$ by one common renaming. This gives each
child $Y$ a palette $F_Y$ of size $y_Y^2$, disjoint from $F_{Y'}$
whenever $YY'$ is an edge of $J$. Only the numerical bound is needed in this step.

\subsection{Two applications of token allocation}\label{sec:deliver}

\paragraph{Starting a row.}
For each $i\in L$ apply Lemma~\ref{lem:tokens} to $H=B_i$ with one
token for each $j\in L$, supported on $B_j\cap H$. The hypotheses
follow from Lemma~\ref{lem:row} and \eqref{eq:clique}.
At a first stop $D$ the tokens meeting $C\subseteq D$ but not covering
$D$ are the labels in $\U(C)\setminus S_D$. Thus the assigned set
$T_D\subseteq S_D$ has size $r(D)$. Deliver $\{i\}\times T_D$ to $D$.

\paragraph{Continuing below a prime step.}
Fix a child $Y$ of $X$. Make a single application to $H=Y$ for all
rows in $S_X$. Use one token for each $j\in L\setminus S_X$ with
support $B_j\cap Y$. Add a set $M_Y$ of $y_Y$ further tokens, called
\emph{placeholders}, each covering all of $Y$.
Lemma~\ref{lem:row} gives the component condition, and
\eqref{eq:child} supplies exactly the deficit needed in \eqref{eq:hall}.
Let $D$ be a first stop in $Y$. Write $M_D'\subseteq M_Y$ for its
assigned placeholders and $T_D$ for its assigned labels in this
application. Since $S_X\subseteq S_D$, the count subtracted in
\eqref{eq:target} is again $|\U(C)\setminus S_D|$. Hence
\begin{equation}\label{eq:split}
 x=|M_D'|,\qquad T_D\subseteq S_D\setminus S_X,\qquad x+|T_D|=r(D).
\end{equation}

Choose one bijection $\phi_Y:M_Y^2\to F_Y$ for the whole child.
Deliver to $D$ the set of actual ordered pairs
\begin{equation}\label{eq:delivery}
              \phi_Y\bigl((M_D')^2\bigr)\ \cup\ (S_X\times T_D).
\end{equation}
The bijection selects colors already present in $F_Y$ and does not
change their coordinates. The two sets lie in $S_D^2$ and are disjoint
because only the first uses second labels in $S_X$. For $y_Y=0$ the
bijection is empty.

Completely joined first stops within $Y$ get disjoint deliveries.
Indeed, their assigned placeholder sets are disjoint, as are their
assigned sets of second labels. Using the same bijection on the two
placeholder squares preserves disjointness. The same conclusion holds
for the initial application in a row. Across adjacent children of $X$,
the palettes $F_Y$ are disjoint by the quotient coloring and no label
outside $S_X$ occurs on both sides by Lemma~\ref{lem:quotient}.

\section{Pooling the incoming colors}\label{sec:finish}

\subsection{The integer budget}

Make all initial deliveries, then process the distinct stops in decreasing
order of size, breaking ties arbitrarily. Each predecessor of $D$ strictly
contains $D$. In a row with predecessor $X$, the stop $D$ is a first
stop in the unique child of $X$ containing it. Thus when we reach $D$,
every row containing it has contributed through exactly one application.
Write $s=s_D>0$ and $r=r(D)$.

By Lemma~\ref{lem:sync}, the groups of
incoming rows partition $S_D$. Colors from different groups are disjoint
by their actual first coordinates. For the group $S_X$ of size $a$,
\eqref{eq:delivery} supplies $x^2+a(r-x)$ colors, and
\[
 0\leq x\leq r,\qquad x\leq y_Y\leq r(X)\leq a,\qquad
 0\leq r-x\leq s-a.
\]
The last inequality counts the available labels in $S_D\setminus S_X$.

\begin{lemma}\label{lem:budget}
Under these inequalities,
\begin{equation}\label{eq:budget}
                         s\bigl(x^2+a(r-x)\bigr)\geq ar^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put $u=r-x$, $v=a-x$, and $w=s-a-u$. All three are nonnegative.
Substituting $r=x+u$, $a=x+v$ and $s=a+u+w$ gives
\[
 s\bigl(x^2+a(r-x)\bigr)-ar^2=x^2w+v^2u+auw\geq0.\qedhere
\]
\end{proof}

An initial row contributes $r$ colors and $sr\geq r^2$.
Multiply each contribution by $s$ and sum over the partition.
The sum is at least $sr^2$, so $D$ receives at least $r^2$ distinct
colors. Retain any $r^2$ of them as $\calP_D$. For a nonsingleton stop
perform the quotient coloring and deliveries of Section~\ref{sec:quotient}.
For a leaf $D=\{v\}$ set $P_v=\calP_D$. Every vertex occurs at a leaf
and $|P_v|=b_v^2$ by \eqref{eq:res}. The size order is valid even when
two incomparable stops contribute to the same leaf.

\subsection{Following one actual pair}\label{sec:proper}

Fix a pair $(i,j)$. Its first coordinate confines it to the tree of
$B_i$. At each stop $D$ of this tree, only the group containing $i$ can
supply this pair. If $D$ has no predecessor in this row, the pair must
come from the initial allocation for $i$. Otherwise let $X$ be its
predecessor. Whenever $j\in S_X$, the second part of
\eqref{eq:delivery} cannot supply the pair. It must have been retained
at $X$ and passed through the palette of the child containing $D$.
In particular, once $j$ is common at a stop, it stays common at each
descendant stop. If a leaf below that stop uses $(i,j)$, tracing back
therefore forces its delivery to the stop.

The bijections in \eqref{eq:delivery} act on placeholders. They leave
the coordinates of the actual pairs unchanged.

Suppose adjacent vertices $u,v$ both receive $(i,j)$ at their leaves.
Let $Z$ be the lowest node of the tree of $B_i$ containing both, and
$Y_u,Y_v$ its children containing them respectively. These are distinct
and completely joined. In particular $Z$ is not a union.

\paragraph{Prime step.}
If $j\notin S_Z$, the two children could not both meet $B_j$ by
Lemma~\ref{lem:quotient}. If $j\in S_Z$, trace the pair up both paths.
It must pass through both $F_{Y_u}$ and $F_{Y_v}$, contradicting the
quotient coloring.

\paragraph{Join.}
The support $B_j\cap Z$ meets both $Y_u$ and $Y_v$, so it is connected
by the join edges. Lemma~\ref{lem:row} makes it a module of $Z$.
By Lemma~\ref{lem:tree} it contains every child it meets, in particular
$Y_u$ and $Y_v$. It may miss other children of $Z$.

Consider the application of Lemma~\ref{lem:tokens} that visits $Z$ in
row $i$. This is the initial application for $i$ or the application in
a child of the nearest strict ancestor stop of $Z$. Let $D_u,D_v$ be
its first stops on the two paths. They lie in $Y_u,Y_v$ respectively.
Thus $j$ is common at both stops and at every later stop on those paths.
Tracing back forces $(i,j)$ to have been delivered to both $D_u$ and
$D_v$ in this same application. These stops are completely joined, so
their deliveries are disjoint by Section~\ref{sec:deliver}. This final
contradiction proves properness and completes the induction for
Theorem~\ref{thm:main}.\hfill$\square$

\section{Eleven vertices and two predecessors}\label{sec:example}

On the first side take a path $a_1a_2a_3a_4$ and an isolated vertex $p$.
On the second take a path $c_1c_2c_3c_4$ and an isolated vertex $q$.
Add all edges between the two sides. Finally add $v$ adjacent precisely
to $a_1,a_4,c_1,c_4$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
  pt/.style={circle,fill=black,inner sep=1.6pt}]
  \foreach \d in {-1,1}{
    \draw[dashed,rounded corners=7pt] (\d*1.08,-1.22) rectangle (\d*4.0,1.22);
  }
  \node[pt,label=above:$v$] (v) at (0,0) {};
  \node[pt,label=above:$p$] at (-3.55,0) {};
  \node[pt,label=above:$q$] at (3.55,0) {};
  \foreach \d/\letter in {-1/a,1/c}{
    \node[pt,label=above:$\letter_1$] (one) at (\d*1.45,.68) {};
    \node[pt,label=above:$\letter_2$] (two) at (\d*2.67,.68) {};
    \node[pt,label=below:$\letter_3$] (three) at (\d*2.67,-.68) {};
    \node[pt,label=below:$\letter_4$] (four) at (\d*1.45,-.68) {};
    \draw (v)--(one)--(two)--(three)--(four)--(v);
  }
\end{tikzpicture}\\[3pt]
{\small Every vertex in the left box is adjacent to every vertex in the right box.\\
These 25 edges are omitted. The two pentagons meet at $v$.}
\end{center}

A graph with connected complement cannot straddle the two sides
of a join. This applies to $P_5$ (its complement contains the spanning
path $3,1,4,2,5$ in path order) and also to $P_5$ minus any vertex,
which is disconnected or a $P_4$. Thus a putative induced $P_5$,
with or without $v$, would lie in one side together with $v$.
Each side with $v$ induces just a pentagon and an isolated vertex.

Give $p,q$ weight three each, $v$ weight four and all path vertices weight
one. A clique avoiding $v$ has weight at most three from either side.
One through $v$ adds at most one endpoint from each side. Hence
$Q=\{p,q\}$ is maximum of weight six. Let $A,B$ be its respective label
triples. The $a_i$ have list $A^2$, the $c_i$ have list $B^2$, and $v$
has list $(A\cup B)^2$.

In each row of $A$ the first pentagon $X_A$ on $v,a_1,\ldots,a_4$
is a stop alongside the isolated $p$. Its complement is a pentagon too.
Its children are singletons. Indeed a proper module has an outside
neighbor by connectedness, hence size at most two by the degree bound,
and no two pentagon vertices have the same neighbors outside the pair.
Here $S_{X_A}=A$. In \eqref{eq:child} the three outside labels in $B$
reduce the weight of $v$ from four to one. All five child weights are
therefore one. In \eqref{eq:res} the same subtraction applies exactly
to cliques containing $v$, giving $r(X_A)=2$. The pentagon has four
pooled colors available. The situation for $X_B$ is symmetric.

The leaf $\{v\}$ has predecessors $X_A$ and $X_B$. From $X_A$ it needs
four tokens, forcing the one placeholder and all three labels of $B$.
The rectangles below are disjoint since the pairs are ordered.
The vertex $v$ can keep any sixteen of the twenty colors.
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
 \text{Predecessor}&\text{Old colors}&\text{New colors}&\text{Total}\\[2pt]
 X_A&\text{one in } A^2&A\times B&1+9\\
 X_B&\text{one in } B^2&B\times A&1+9
\end{array}
\]

\section{The role of the lists and the demands}\label{sec:variants}

\paragraph{Which properties of the lists suffice?}
Keep $G$ and $b$ as in Theorem~\ref{thm:main}. The sets $S_v$ have two properties.
First, each clique $C$ satisfies $b(C)\leq|\bigcup_{v\in C} S_v|$.
Second, for $B_i=\{v:i\in S_v\}$, each component of $B_i\cap B_j$
is a module in both rows. These two conditions suffice for the same
assignment of $b_v^2$ pairs from $S_v^2$ for \emph{any} finite sets
$S_v$ on a $P_5$-free graph.

Indeed, discard zero weights as before. The component condition passes
to restrictions by the last step of Lemma~\ref{lem:row}, so the stops
synchronize and both token allocations apply. The only other use of a
label owner was to ensure that a quotient has fewer vertices than $G$.
Now Theorem~\ref{thm:main} is available on every $P_5$-free quotient,
even one of the same order. Its numerical bound supplies the palettes
$F_Y$ directly. The deliveries and the proof of properness are unchanged.

\paragraph{Arbitrary integer demands.}
For $G$ still $P_5$-free, rounding $\sqrt{d_v}$ up to an integer
gives $\chi_d(G)\leq 2W(d)^2$, since $(k+1)^2\leq 2(k^2+1)$ for
integers $k\geq0$. Three applications of Theorem~\ref{thm:main} give
\[
                  \chi_d(G)\leq \frac{40}{21}\,W(d)^2 .
\]
For $c\in\{1,4/7,1/3\}$ use weights $\lfloor\sqrt{c\,d_v}\rfloor$ and a
separate palette. Each clique has weight at most $\sqrt c\,W(d)$,
so these palettes together cost at most $(1+4/7+1/3)W(d)^2$ colors.
We can discard excess colors at each vertex since for every integer $t\geq0$,
\[
 f(t)=\lfloor\sqrt t\rfloor^2+\lfloor\sqrt{4t/7}\rfloor^2+
       \lfloor\sqrt{t/3}\rfloor^2\geq t .
\]
Since $f$ is nondecreasing, checking $f(t)\geq t$ also covers the
integers through $f(t)$. Starting at $1$ and taking $f(t)+1$ as the
next test gives $1,2,3,4,7,10,15,18,30$, settling $1\leq t<30$.
The case $t=0$ is immediate.
For $n=\lfloor\sqrt t\rfloor\geq5$, the last two floors are at least
$\lfloor3n/4\rfloor\geq n/2$ and $\lfloor n/2\rfloor\geq(n-1)/2$.
Their squares sum to at least $(n^2+(n-1)^2)/4\geq 2n\geq t-n^2$.

The factor $40/21$ is best for this particular rounding rule with any
fixed finite sequence $c_1\geq c_2\geq\cdots\geq0$ and total charge
$\sum_i c_i$. Pad with zeros. Suppose the charge is smaller and
$\sum_i\lfloor\sqrt{c_i t}\rfloor^2\geq t$ for every integer $t\geq0$.
Taking $t=1,2$ forces $c_1\geq1$ and $c_2\geq1/2$.
If $c_1\geq4/3$, then $c_1<3/2$, $c_2<2/3$ and $c_3<1/6$,
so the sum at $t=6$ is at most $4+1$. Otherwise $t=3$ forces $c_3\geq1/3$.
Now $c_1<9/7$, $c_2<4/7$ and $c_4<1/7$, so the sum at $t=7$ is at most
$4+1+1$. This proves optimality within the rule. It gives no lower
bound on the best constant for multicoloring itself.

\appendix
\section{Sharpness of the exponent}\label{sec:sharp}

Complements of triangle-free graphs give the classical obstruction to
smaller powers, as observed for this question by Nguyen \cite[Section~10]{Ng}.
Kim's Ramsey estimate \cite{Kim} gives a stronger logarithmic factor
than we need. We adapt the elementary argument of \cite[Lemma~4.1]{WP},
using the probabilistic method of Spencer \cite{Sp}, so that the power
bound requires no external Ramsey estimate.

\begin{proposition}\label{prop:sharp}
For every real $d<2$ and every $K>0$ there exists a nonempty $P_5$-free
graph $G$ with $\chi(G)>K\omega(G)^d$.
\end{proposition}

\begin{lemma}[Finite avoidance criterion]\label{lem:avoid}
Let a finite family of events depend on independent random variables.
Join distinct events if their sets of variables intersect. Suppose
$0\leq x_A<1$ for each event and
\begin{equation}\label{eq:avoid}
             \Pr(A)\leq x_A\prod_{B\sim A}(1-x_B).
\end{equation}
Then the probability of avoiding all the events is positive.
\end{lemma}
\begin{proof}
Write $E(I)$ for avoidance of all events in $I$. Induct on $|I|$ to
show that $\Pr(E(I))>0$ and $\Pr(A\mid E(I))\leq x_A$ for $A\notin I$.
For $I=\varnothing$ this follows from \eqref{eq:avoid}. For nonempty
$I$, remove one event and use the preceding case, since the probability
of avoiding the last event conditionally is at least one minus its
parameter, which is positive.

Split $I$ into the neighbors $N$ of $A$ and the remaining events $R$.
The variables of $A$ are disjoint from all those used by $R$ together,
so $\Pr(A\mid E(R))=\Pr(A)$. Exposing the avoidances in $N$ one by
one, each conditioning set has size less than $|I|$. Thus
\[
 \Pr(A\mid E(I))
 \leq \frac{\Pr(A)}{\Pr(E(N)\mid E(R))}
 \leq \frac{\Pr(A)}{\prod_{B\in N}(1-x_B)}
 \leq x_A .
\]
For $N=\varnothing$ the denominator is one. This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:ramsey}
For every integer $k\geq12$ and $m=2^k$ there is a triangle-free graph
$T$ on $m^2$ vertices with stability number $\alpha(T)<256km$.
\end{lemma}
\begin{proof}
Set $n=m^2$, $t=256km$ and $p=1/(10m)$. We have $t\leq n$ since
$256k\leq2^k$ at $k=12$ and doubling preserves this inequality.
Choose each edge independently with probability $p$. For each triple
the bad event is that it spans a triangle, with parameter $2p^3$.
For each $t$-set the bad event is that it is stable, with parameter
$e^{-4kt}$. Events are neighbors when they share an edge variable.
All parameters are at most $1/2$. Since $n=2^{2k}\leq e^{2k}$, the
sum of all stable-set parameters is at most
$n^t e^{-4kt}\leq e^{-2kt}<1/16$.

For a triangle there are at most $3n$ neighboring triangles. The sum of
its neighbors' parameters is at most
$6np^3+1/16<1/2$. The product in \eqref{eq:avoid} is at least one
minus this sum, by successive multiplication. Hence its product with
$2p^3$ exceeds the triangle probability $p^3$.

A stable-set event has at most $\binom{t}{2}n$ neighboring triangles.
Twice the sum of its neighbors' parameters is at most
\[
  2t^2np^3+1/8=\frac{512}{1000}kt+1/8\leq kt.
\]
For $0\leq z\leq1/2$ we have $1-z\geq e^{-2z}$, since
$\log(1-z)+2z$ is nondecreasing there. Thus the product in
\eqref{eq:avoid} is at least $e^{-kt}$. Multiplying by $e^{-4kt}$
gives at least $e^{-5kt}$. The probability of the event is
\[
 (1-p)^{\binom{t}{2}}
 \leq \exp\!\left(-\frac{t(t-1)}{20m}\right)
 \leq e^{-12kt}\leq e^{-5kt},
\]
since $t-1\geq240km$. Lemma~\ref{lem:avoid} now gives the desired graph.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Take $G=\overline T$ from Lemma~\ref{lem:ramsey}. Every stable set
in $G$ has size at most two. Hence $G$ is $P_5$-free, since positions
$1,3,5$ on an induced path would form a stable triple. Each color
covers at most two vertices, whereas $\omega(G)=\alpha(T)<256km$.
For $0\leq d<2$ we obtain
\[
 \frac{\chi(G)}{\omega(G)^d}
 \geq \frac{2^{(2-d)k}}{2(256k)^d}\longrightarrow\infty .
\]
For $d<0$ use the case $d=0$ and $\omega(G)\geq1$.
\end{proof}

\pagebreak
\section*{Verification}
The accompanying program constructs and checks list multicolorings for
every maximum clique of each $P_5$-free isomorphism type through eight
vertices with unit weights. It also tests weighted instances, including
the example of Section~\ref{sec:example} and joins where a shared label
misses a child. It checks the budget identity and the rounding rule on finite ranges,
as well as arithmetic estimates used in Lemma~\ref{lem:ramsey}. The proofs above
are independent of these computations.

The companion Lean~4 archive proves all eleven numbered statements,
including the prescribed lists of Theorem~\ref{thm:main} and the full
range of real exponents in Proposition~\ref{prop:sharp}. Its proofs
use only the standard axioms of propositional extensionality, choice
and quotient soundness. The example in Section~\ref{sec:example}, the
deductions in Section~\ref{sec:variants} and the Python checks are
outside this formalization.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}